\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\title{Linear depolarization error for a fixed Ising sweep}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: 0009-0004-1291-515X}
\date{26 December 2026 (revised disclosure, references and estimate clarification)}
\begin{document}
\maketitle
\begin{abstract}
We compare the final domain-wall densities of noisy and clean transverse-field Ising sweeps, starting from a product state and crossing criticality under a fixed linear ramp. Independent on-site depolarization changes the final density by at most \(C\gamma T\) in the thermodynamic limit, uniformly in the duration \(T\), rate \(\gamma\), and positive coupling \(J\). The covariance dynamics retain the full physical string lengths. A momentum-weighted decomposition of the actual preparation gives a bounded commutator with the string-length multiplier, while opposite time directions provide integrable derivative estimates for the aligned component. The result compares a fixed protocol to its own clean evolution and does not optimize the protocol.
 The signed slow-sweep coefficient is strictly positive and controls the actual finite-noise excess uniformly whenever $\gamma T\sqrt{JT}\to0$, even along paths on which $\gamma JT^2$ grows without bound.
\end{abstract}
\noindent\textbf{Theorem.} For the protocol below, let \(\varepsilon(T,\gamma)\) be the thermodynamic-limit final domain-wall density at fixed \(T\) and \(\gamma\). There is an absolute \(C\) such that, for \(J,T>0\) and \(\gamma\ge0\),
\[
|\varepsilon(T,\gamma)-\varepsilon(T,0)|\le C\gamma T .
\]
The clean reference uses the same product preparation and ramp.
\section{Exact covariance dynamics}\label{exact-covariance-dynamics}

Use \(\hbar=1\), \(s=t/T,\ \tau=JT,\ g=2(1-s)\). On the ring take \[
 H=-J\sum_j(Z_jZ_{j+1}+gX_j),\qquad
 \dot\rho=-i[H,\rho]+\gamma\sum_j[(I_j/2)\otimes{\rm tr}_j\rho-\rho].
\] Start in \(|+\rangle^{\otimes N}\) with \(X|+\rangle=|+\rangle\).
Translation invariance gives
\(\varepsilon_N=(1-\langle Z_0Z_1\rangle)/2\) at \(s=1\).

At each fixed \(T,\gamma\ge0\) we may compute the limiting bond on
growing open intervals centered on it. Indeed the finite-range
time-dependent Markovian quasilocality estimate of
\href{https://arxiv.org/abs/1111.4210}{Barthel and Kliesch, Theorem 2} (Phys. Rev. Lett. 108, 230504 (2012), \href{https://doi.org/10.1103/PhysRevLett.108.230504}{DOI}),
applied to a common interior interval, bounds the truncation errors on
both geometries by a polynomial in the boundary distance times an
exponential decaying in that distance at fixed time. The terms are
uniformly bounded at fixed rates, the interaction graph has bounded
degree and polynomial growth, and the restricted initial states agree.
This step only identifies the limit. It avoids any fixed parity
assumption for a noisy ring.

On an open interval put \[
 c_j=(\prod_{\ell<j}X_\ell)Z_j,\quad d_j=(\prod_{\ell<j}X_\ell)Y_j.
\] Then \(ic_jd_j=X_j,\ id_jc_{j+1}=Z_jZ_{j+1}\). Write
\(w=(c_1,d_1,\ldots)\), \(G_{ab}=\langle i[w_a,w_b]/2\rangle\). For
\(H=iw^t A w/4\) with real skew \(A\), the Hamiltonian gives
\(\dot G=[A,G]\) by the Majorana relations. Every distinct pair at site
displacement \(r\) has a Pauli product nontrivial on exactly \(1+|r|\)
sites, including both endpoints when distinct. The adjoint replacement
kills it on each occupied site and fixes it elsewhere. Thus the
dissipative term on that entry is exactly \(-\gamma(1+|r|)G_{ab}\). No
Gaussian closure assumption is used.

For clarity, the limiting entry equations follow also by iterating the
commutator with the diagonal damping exponentiated between steps.
Absolute row sums of the commutator acting on entries are bounded by
\(CJ\), and each step moves at most one endpoint by one site. The order
\(m\) term for a fixed output entry is bounded by \((CJT)^m/m!\), since
initial entries are bounded by one and damping is contractive. Each
fixed order stabilizes in the interior. Starting from the bond,
differentiating any path\textquotesingle s total damping at zero costs
at most \(T(2+m)\). These summable bounds justify the infinite dynamics
and the right derivative at fixed \(T\), without differentiating an
uncontrolled finite-size error.

Use the block symbol \(M(k)=i\sum_r G_{0,r}e^{ikr}\),
\(-\pi\le k\le\pi\), and identify traceless Hermitian matrices with real
vectors via Pauli matrices, with dot product \({\rm tr}(UV)/2\). The
initial and readout unit vectors \(u,v(k)\) have matrices \[
 U=\begin{pmatrix}0&i\\-i&0\end{pmatrix},\qquad
 V=\begin{pmatrix}0&-ie^{-ik}\\ie^{ik}&0\end{pmatrix}.
\] Indeed the initial covariance has only onsite blocks, and integrating
\({\rm tr}(VM)/2\) gives \(G_{d_0,c_1}\) by skew symmetry. The symbol of
\(iA\) is \(-2J(gU+V)\). Thus \(h=gu+v\) has fixed planar coordinates
\((g-\cos k,\sin k)\) in a suitable orthonormal basis starting with
\(u\). Write \[
 r_h=|h|=\sqrt{(g-1)^2+2g(1-\cos k)},\qquad n=h/r_h.
\] The single undefined point of \(n\) will be omitted. With
\(D=|{-i\partial_k}|\) the multiplier \(|r|\), the symbol vector obeys
\[
 \partial_s m=-4\tau h\times m-\gamma T(1+D)m.
\] The trace stays zero. The path expansion above also justifies Fourier
transformation for this preparation, since initially only displacement
zero contributes and order \(m\) reaches at most displacement \(m\).

\section{Clean rotations near the
crossing}\label{clean-rotations-near-the-crossing}

In what follows \(C\) may increase. Put \(q=|k|,\ d=|g-1|=2|s-1/2|\).
Uniformly \(r_h\asymp d+q\), by the formula above for \(g\ge1/2\) and
the positive gap otherwise. Choose a local planar angle \(\theta\) of
\(h\) for \(q>0\). Direct differentiation gives \[
 |\theta_s|\le Cq/(d+q)^2,\quad
 |\theta_k|\le C/(d+q),\quad
 |\theta_{sk}|\le C/(d+q)^2,\quad
 |(r_h)_k|\le Cq/(d+q). 
\] Here \(\theta_s=2\sin k/r_h^2\) in the indicated coordinates and
\((r_h)_k=g\sin k/r_h\). In particular \[
 \|Dn(s)\|_2=\|\partial_k n(s)\|_2\le C d^{-1/2}\quad(d>0). 
\]

\subsection{Segment tracking}\label{segment-tracking}

For any clean solution starting aligned with \(n\) at either end of a
time segment, its distance from \(n\) at the other end is at most \[
 C\min\{1,1/[\tau(q+d_*)^2]\},\qquad d_*=\min_{\rm segment} d. 
\] To prove it let \(P(s,z)\) transport from \(z\) to \(s\). The error
is the oriented integral of \(-P(s,z)n_z\). Since
\(\partial_z P=4\tau P[h\times]\), set \(F=-n\times n_z/r_h\), so
\(h\times F=n_z\). Integration by parts bounds the error by the endpoint
norms of \(F\) and the integral of \(|F_z|\), divided by \(4\tau\). The
planar normal is fixed and \(F\) is proportional to \(\sin k/r_h^3\)
along it. Thus \[
 |F|\le Cq/(d+q)^3,\qquad |F_z|\le Cq/(d+q)^4.
\] Integration on the two linear branches of \(d\) proves the segment estimate, using
also the trivial distance bound two.

Let \(a_*(0)=n(0)\) and \(b(1)=v=n(1)\) define clean evolutions forward
and backward, respectively. For \(a_*\) on the interval \([0,s]\) with
\(s<1/2\), or \(b\) on \([s,1]\), write \(\delta\) for the minimum of
\(d\) on that interval. In a locally rotated frame \(B=R(-\theta)y\) the
precession vector is \(-4\tau r_h e_1-\theta_s e_3\) and the initial or
terminal vector is \(e_1\), independent of \(k\). Differentiation in
\(k\) and orthogonality give, at the opposite endpoint, \[
 |y_k|\le |\theta_k|+\int\bigl(|\theta_{zk}|+4\tau |(r_h)_k|\,|y-n|\bigr)\,dz .
\] The segment estimate applies also at each intermediate point, with
the same lower bound \(\delta\). For \(q+\delta>0\), the preceding
display is bounded by \[
 C\left[\frac{1}{q+\delta}
 +\tau q \log\!\left(\frac{16}{q+\delta}\right)
 \min\!\left(1,\frac{1}{\tau(q+\delta)^2}\right)\right]
 \le \frac{C\log(16/(q+\delta))}{q+\delta}.
\] Here the integral runs on at most two monotone branches of \(d\); the
factors are estimated by integrating \((q+d)^{-2}\) and \((q+d)^{-1}\).
The rotating frame is local in \(k\), so no periodic angle is required.
For \(w=e^{ik}-1\) and \(Q=1+D\) this yields \[
 \int_0^{1/2}\!\|Q a_*(s)\|_2\,ds \le C,\qquad
 \int_{1/2}^1\!\|Qb(s)\|_2\,ds\le C,\qquad
 \sup_{s\in[0,1]}\|Q(\overline w b(s))\|_2\le C.
\] In the first two estimates \(\delta=d(s)\), the \(L^2\) bound is
\(C\log(16/d)/\sqrt{d}\), and its time integral is finite. In the third
estimate \(|w|\le q\) so that the remaining logarithm is square
integrable even at the crossing; use \(\|Df\|_2=\|f_k\|_2\) and the
product rule.

For use in Section 7, the unsimplified segment estimate gives a stronger
unweighted bound on the early half. For $b(s)$ with $s\le 1/2$,
$\delta=0$, so
\[
 |b_k(s,k)|\le C\{q^{-1}
       +\log(16/q)\min(\tau q,q^{-1})\},\quad q>0.
\]
Differentiating the laboratory rotation with the smooth terminal data
$v(k)$ also gives $|b_k|\le C(1+\tau)$ pointwise. For $\tau\ge 1$,
combine these using $\min(a,b+c)\le\min(a,b)+c$ and
$\min(\tau q,q^{-1})\le\sqrt\tau$. The squared integral of
$\min(\tau,q^{-1})$ is $O(\tau)$, and $\log(16/q)$ is square integrable.
Thus $\sup_{0\le s\le 1/2}\|Qb(s)\|_2\le C\sqrt\tau$ for $\tau\ge 1$.
This estimate follows without a pointwise adiabatic approximation at $q=0$.

\section{Uniform comparison at nonzero
noise}\label{uniform-comparison-at-nonzero-noise}

Set \(\lambda=\gamma T\). Let \(U_\lambda(t,s)\) be the covariance
evolution from \(s\) to \(t\) with generator \(A(s)-\lambda Q\), where
\(A(s)\) is the bounded clean skew multiplication operator. On the
complexified \(L^2\) circle the evolution is a contraction:
\(e^{-t\lambda Q}\) is contractive and \(A(s)\) is skew-adjoint. For
example, the bounded-perturbation integral equation yields the
evolution, and differentiation for smooth inputs followed by density
gives the contraction. At fixed \(\tau\) smoothness for smooth inputs
follows by the same integral equation in each Sobolev norm. All pairings
below use normalized circle measure and the Hermitian inner product.

First compare clean and noisy evolutions starting from \(n(0)\). Up to
\(s_*=1/2\), Duhamel with the noisy propagator bounds their \(L^2\)
difference by \(\lambda\int_0^{s_*}\|Q a_*\|_2\, ds\le C\lambda\). From
\(s_*\) to \(1\), pair with the clean backward bond \(b(s)\); the
readout change on this interval is bounded by
\(\lambda\int_{s_*}^1\|Q b\|_2\,ds\), using the norm of the noisy
evolution, at most one. The error already present at the split
contributes at most \(C\lambda\) since the clean propagator is
orthogonal.

The actual preparation differs from \(n(0)\) by \(w z_0\), where
\(z_0=(u-n(0))/w\) extends smoothly at zero and has uniformly bounded
\(L^2\) norm. This follows from \(g(0)=2\), the smooth gapped axis
there, and \(n(0,0)=u\). Let \(z_\lambda(s)=U_\lambda(s,0)z_0\).
Multiplication by \(w\) commutes with \(A(s)\) and \([Q,w]\) is a
Fourier shift with magnitudes at most one, since
\(\big||r+1|-|r|\big|\le1\). The difference between the noisy evolution
of \(w z_0\) and \(w z_\lambda(s)\) therefore solves a forced noisy
equation with forcing \(-\lambda[Q,w]z_\lambda\) and zero initial data.
Its final \(L^2\) norm is at most \(\lambda\|z_0\|_2\).

In the clean dynamics the corresponding equality is exact. To compare
the final readouts of \(w z_\lambda(1)\) and \(w z_0(1)\), where
\(z_0(s)=U_0(s,0)z_0\), use a clean backward test
\(U_0(s,1)(\overline w v)=\overline w b(s)\). Duhamel and
self-adjointness of \(Q\) give the bound \[
 \lambda\int_0^1 \|Q(\overline w b(s))\|_2 \|z_\lambda(s)\|_2\,ds
 \le C\lambda .
\] Combining the two preparation components proves the claim, including
the factor one-half relating the bond to domain-wall density. Even
though a complex weight was used in the proof, the physical bond and
both physical covariance evolutions are real.

\section{Uniform remainder near zero noise}
Let \(\chi(T)=\partial_{\gamma+}\varepsilon(T,0)\). In addition to the
finite-noise bound, the same comparison implies
\[
|\varepsilon(T,\gamma)-\varepsilon(T,0)-\gamma\chi(T)|
\le C\lambda\min\{1,\lambda(1+\tau)\}.
\]
To see this without interchanging limits, divide the Duhamel expressions
in the preceding proof by \(\lambda>0\). The aligned contribution on the
early interval pairs \(Q a_*(s)\) with the noisy backward transport of
\(b(1/2)\) from the midpoint. The late term pairs \(Qb(s)\) with the
noisy forward aligned evolution. The two mismatch terms pair
\(Q(\overline w b(s))\) with \(z_\lambda(s)\), and pair
\([Q,w]z_\lambda(s)\) with the noisy backward transport of \(v\).
All three derivative norms were bounded integrably above, and the
commutator is bounded. In each of these pairings replace the remaining
noisy fields by their clean versions. In the laboratory coordinates a
clean field with initial or terminal data \(y_{\rm in}\) satisfies
\(\|y_k(s)\|_2\le\|(y_{\rm in})_k\|_2+C\tau\|y_{\rm in}\|_2\)
by differentiating the rotation equation. The clean backward
midpoint trajectory is the restriction of \(b\), so it incurs the same
order bound. A second Duhamel comparison, now in \(L^2\) using a noisy
contraction, bounds each replacement error by
\(C\min\{1,\lambda(1+\tau)\}\). The clean value of the total divided
expression is the existing right derivative in \(\lambda\) at zero, hence
\(\chi(T)/T\). Multiplying back by \(\lambda\) gives the stated error.
This does not show uniform linear-response accuracy at fixed
positive \(\gamma T\).
\section{Consequences and limits}\label{consequences-and-limits}

For every fixed \(T,J>0\), the convergent path expansion gives the right
derivative at zero noise. The uniform finite-noise comparison
consequently implies \(|\partial_{\gamma+}\varepsilon(T,0)|\le CT\). It
assumes neither Gaussianity of the spin state under noise nor
short-support covariance strings. The uniform comparison alone does not assert a sign or matching lower bound, and no small clean defect density or optimal-control scaling
is used. The analysis concerns the specified smooth linear sweep from
the actual product state.

\href{https://doi.org/10.1103/PhysRevLett.95.245701}{Dziarmaga (2005)} treats the
clean Ising transition; its excitation asymptotics are not used here.
The dissipative reduction uses the stated spin replacement channel and
the true string length. The literature comparison is selective; no
priority claim is made.
See also L. Tao, \emph{Domain-wall limits for a bounded analog Ising sweep with
and without onsite dephasing},
\href{https://doi.org/10.5281/zenodo.25471414}{Zenodo (2026), DOI 10.5281/zenodo.25471414}.
That work studies optimized bounded controls starting from an interacting
ground state, distinguishes dephasing from depolarization, and gives a
depolarization lower bound without a matching upper bound. The present
fixed linear sweep starts from a product state and compares its actual
noisy evolution with its own clean reference, not the optimized defect density.
\section{A strictly positive slow-sweep coefficient}
In this and the next section write $B=1+D$, the damping multiplier
denoted by $Q$ in the preceding sections.
\label{sec:susceptibility}
Let $\chi(T)=\partial_{\gamma+}\varepsilon(T,0)$ in the
thermodynamic limit taken first. For the same ramp and product input
the signed susceptibility has the limit
\begin{equation}\label{eq:chi-positive}
 \frac{\chi(T)}{T}\longrightarrow C_*=
 \frac12\int_0^1\int_{-\pi}^{\pi}
       p(k)n(s,k)\cdot Bn(s,k)\,\frac{dk}{2\pi}\,ds
 \ \ge\frac{\sqrt3}{4},\qquad JT\to\infty ,
\end{equation}
where $p(k)=(2-\cos k)/\sqrt{5-4\cos k}$ is the overlap of
the actual initial vector $u$ with the initial axis $n(0,k)$.
The integral is understood with the critical time excluded
as a null set. It is finite. In particular the upper bound
on the susceptibility is attained in order with positive sign;
the constant would in general change if the preparation were
replaced by the initial interacting ground state.

\paragraph{Longitudinal part.}
Use the exact fixed-$T$ signed derivative of the covariance
pairing, which is $\frac12\operatorname{Re}\int\langle a,Bb\rangle ds$
for $\chi(T)/T$. Write the clean forward trajectory as
$a=pf+t$, where $f$ is the transported aligned unit axis and $t$
transports the initial transverse component. The latter obeys
$|t(s,k)|\le C|k|$ because the preparation mismatch in the
transverse component is $O(|k|)$ and the clean rotations preserve
pointwise length. The earlier tracking estimate gives pointwise
convergence of $f,b$ to $n$ away from critical momentum and strong
$L^2$ by boundedness. On $s<s_*$ put $B$ on $pf$; on $s>s_*$
leave it on $b$. The corresponding $H^1$ bound on the differentiated
factor is $C\log(16/d)/\sqrt d$, $d=|g(s)-1|$, integrable in $s$.
At each such fixed $s$, the differentiated factor converges weakly
in $L^2$ to the derivative multiplier of its limiting field by
self-adjointness of $B$ and density of smooth tests; the other
converges strongly. Thus the aligned term tends to the integral
in \eqref{eq:chi-positive}. The transverse term is uniformly
bounded in time by $\|t/|k|\|_2\,\||k|Bb\|_2$ from the earlier
weighted commutator estimate. This excludes concentration of the
time integral at the crossing.

\paragraph{Transverse part.}
Here it is essential to retain the small terminal corrections
before applying the string-length multiplier. Restrict first
to compact momentum intervals strictly inside $(0,\pi)$ or
$(-\pi,0)$. Write $E(s,k)$ for the planar rotation from the first
basis axis to $n(s,k)$, $R=|h(s,k)|$ for the positive length of the
Hamiltonian symbol, and $\Phi(s,z,k)=4\int_z^s R(x,k)dx$.
On such intervals the forward transverse trajectory has leading
form $E(s)\mathcal R_1(-\tau\Phi(s,0))V_a$, with $V_a$
the fixed transverse endpoint datum and $\mathcal R_1$ the
rotation about axis one. In the rotating frame the generator is
$(-4\tau R e_1-\theta_s e_3)\times$. Inserting the leading
transverse rotation leaves an order-one longitudinal residual.
If its components are $(0,y,z_3)$, the correction
$-\theta_s z_3 e_1/(4\tau R)$ cancels it since
$(z_3)_s=-4\tau R y$. The residual is $O(\tau^{-1})$ and its
momentum derivative $O(1)$ by direct differentiation and the
bounded local gap. The propagator derivative is $O(\tau)$ by
Duhamel and orthogonality, yielding an $O(\tau^{-1})$ forward
amplitude error with $O(1)$ derivative.

For the backward aligned trajectory choose a smooth first and
second order slow axis
$n+\tau^{-1}c+\tau^{-2}d_2$, with
$c=n\times n_s/(4R)$ and $d_2$ chosen to cancel the transverse
part of $c_s$ at the next order. Here $c_s$ is perpendicular
to $n$ because the physical axes are planar and $c$ is perpendicular
to that plane. In the convention of this section the generator is
$-4\tau R n\times$, so this $c$ solves $-4R n\times c=n_s$.
The approximate solution has residual and momentum derivative
$O(\tau^{-2})$ locally. Its terminal mismatch of order
$\tau^{-1}$ propagates as a transverse rotation with phase
$-\tau\Phi(s,1)$, with the forward estimate just proved applied
in the reverse direction. The backward expansion is therefore
$n+\tau^{-1}c-\tau^{-1}E(s)\mathcal R_1(-\tau\Phi(s,1))V_b$
plus an error with amplitude $O(\tau^{-2})$ and derivative
$O(\tau^{-1})$ on the interval. Here $V_b=E(1)^{-1}c(1)$.
The first correction is smooth, but the derivative of the
oscillating terminal correction can remain of order one.

For a smooth regular cutoff $F$ and a real smooth phase $\phi$
with derivative of fixed nonzero sign on its support,
$\tau^{-1}|D|(F e^{i\tau\phi})-
 |\phi'|F e^{i\tau\phi}\to0$ in $L^2$.
For example when $\phi'>0$, compare $|D|$ to $-i\partial_k$:
only the negative Fourier indices differ. Integration by parts
in $\tau\phi(k)-rk$ bounds each such Fourier coefficient by
$C_m(\tau+|r|)^{-m}$, which is square summable after multiplication
by $|r|/\tau$. The sign-reversed argument is identical.
Apply the lemma to the transverse terminal correction, retaining
both conjugate phases. The paired phase with the forward component
is the full sweep phase $\Phi(1,0,k)$, not an artificially cancelled
difference of durations. Indeed
$\Phi(s,0)-\Phi(s,1)=\Phi(1,0)$.
Its derivative is nonzero on the regular intervals, since
$\partial_k R=g(s)\sin k/R$ has a fixed sign there. Pairing
the incoming transient with the smooth aligned term also vanishes
by nonstationary integration.

To use the genuine multiplier locally, insert a cutoff equal to
one on a neighborhood of the test interval. The excluded component
of $b-n$ tends to zero strongly and its image on the test interval
has a bounded off-diagonal kernel. In fact
\[
 |D|F(k)=\mathrm{PV}\int
      \frac{F(k)-F(l)}{1-\cos(k-l)}\,\frac{dl}{2\pi}.
\]
One checks the normalization on Fourier modes using the squared
geometric sum. The discarded transverse pairing near $0$ or
$\pm\pi$ costs at most $C\sqrt\eta\,\||k|Bb\|_2$ if the
discarded widths are $O(\eta)$. Thus the local nonstationary
calculation yields zero in the limit for the full transverse
pairing at almost every time. The uniform time bound above then
gives zero after integration. Dropping the transient before
applying $|D|$ would not justify this conclusion.

\paragraph{Sign and finite-noise implication.}
For noncritical time, the unit axis satisfies
$n(k)\cdot|D|n(k)=\int[1-n(k)\cdot n(l)]/[1-\cos(k-l)]\,dl/(2\pi)
\ge0$ by the real kernel formula. This is a property of the axis,
not a positivity assumption on any Pauli string. Moreover
$p(k)^2-3/4= (\cos k-1/2)^2/(5-4\cos k)\ge0$.
The identity part of $B$ thus gives the stated lower bound.
The integrated estimate before \eqref{eq:chi-positive} justifies
the limit and finiteness. Combining it with the genuine remainder
estimate in the preceding section gives
\[
 \varepsilon(T,\gamma)-\varepsilon(T,0)
    =(C_*+o(1))\gamma T
 \quad\text{if}\quad JT\to\infty,\quad
       \gamma T(1+JT)\to0,\quad \gamma>0.
\]
This statement concerns a specified bounded sweep, not the
minimum error over control paths.

\section{Uniformity through a growing transverse-attenuation window}
\label{sec:bounded-mu}
The positive coefficient in \eqref{eq:chi-positive} also describes the actual finite-noise
difference. If $r(\tau)>0$ and $r(\tau)\to0$, then
\[
 \lim_{\tau\to\infty}\sup_{0<\lambda\sqrt\tau\le r(\tau)}
 \left|\frac{\varepsilon(T,\gamma)-\varepsilon(T,0)}{\lambda}
             -C_*\right|=0,
 \qquad \lambda=\gamma T,\quad \tau=JT .
\]
Equivalently, the limit holds along every path with $\lambda\sqrt\tau\to0$.
In particular, for every fixed $0<\kappa<1/2$ it holds uniformly on
$0<\lambda\tau\le\tau^\kappa$. The dimensionless attenuation parameter
$\lambda\tau$ need not stay bounded. The claim does not cover paths with
$\lambda\sqrt\tau$ bounded away from zero.

\paragraph{Use the exact mixed pairing.}
Retain the exact midpoint decomposition from the finite-noise
proof. For clarity, with $s_*=1/2$, $W$ multiplication by
$e^{ik}-1$, and $Q=[B,W]$, it reads
\[
 \frac{\varepsilon(T,\gamma)-\varepsilon(T,0)}{\lambda}
 =\tfrac12\operatorname{Re}\left\{
 \int_{s_*}^1\langle Bb,m_\lambda\rangle ds+
 \int_0^{s_*}\!
 \big(\langle\beta_\lambda,Bf\rangle
       +\langle Bb,Wz_\lambda\rangle
       +\langle\beta_\lambda-b,Qz_\lambda\rangle\big)ds\right\}.
\]
The midpoint test $\beta_\lambda$ is the noisy reversed transport
of the \emph{clean} midpoint bond, not the full noisy backward
bond. Reverse Duhamel and the earlier early-time
$\|Bb\|_2\le C\sqrt\tau$ bound give
$\sup_{s\le s_*}\|\beta_\lambda-b\|_2
\le C\lambda\sqrt\tau$.
Consequently the last integral is negligible by the commutator
bound and contraction of $z_\lambda$, and the $Bf$ term may use
$b$ in place of $\beta_\lambda$ by the integrable estimate on
$Bf$. Its limit is the aligned contribution with coefficient one
on the early half. We analyze the two remaining forward fields
against the corresponding exact clean tests, without approximating
the difference of final densities before division by $\lambda$.

\paragraph{Deriving the attenuation on compact regular momentum data.}
For smooth input $U(k)=P(k)n(0,k)+E(0,k)V(k)$ compactly supported
away from $0,\pm\pi$, with $V$ transverse, set
$\mu=\lambda\tau$ and
\[
 A_\mu(s,k)=\exp\left[-\mu\int_0^s
                          |\partial_k\Phi(v,0,k)|\,dv\right],
 \qquad
 Y_\mu=A_\mu\,\mathcal R_1(-\tau\Phi(s,0))V .
\]
This ansatz uses full-circle damping. Fix the momentum support in a compact
interval of either sign of $k$ away from $0,\pm\pi$, with a slightly larger
regular neighborhood. There $\partial_k\Phi(s,0,k)$ has fixed sign for
$s>0$, as $\partial_kR=g(s)\sin(k)/R$ with $g(s)=2(1-s)$.
The integral of $g$ up to $s$ is $2s-s^2\ge s$, and $R\le3$.
Hence $|\partial_k\Phi(s,0,k)|\ge c_\eta s$; its upper bound is $C_\eta s$.
For $H(s,k)=\int_0^s|\partial_k\Phi(v,0,k)|\,dv$, we have
$H\ge a_\eta s^2$ and
$|\partial_k^j H|\le C_{\eta,j}s^2$ for $j\le2$ by the fixed sign and
the double time integral. Differentiating $A_\mu=e^{-\mu H}$ therefore
costs only polynomials in $\mu s^2$ times $e^{-a_\eta\mu s^2}$.
The amplitude has uniformly bounded momentum derivatives through order
two for every $\mu\ge0$. In addition,
\[
 \int_0^1\sup_k\big[\mu|\partial_k\Phi(s,0,k)|A_\mu(s,k)\big]ds
 \le C_\eta\int_0^1\mu s e^{-a_\eta\mu s^2}ds\le C'_\eta .
\]
It is the integrated, not the pointwise, time-derivative bound that is uniform.

Here is the strong multiplier bound used in this range. Set $N=\tau s$ and
$\psi=\Phi(s,0,k)/s$, continued smoothly to $s=0$ by
$\psi=4\int_0^1R(sv,k)dv$. If $a$ is a compact amplitude with uniform
$C^2$ bounds on the chosen support, then
\[
 \big\|D(ae^{\pm iN\psi})-N|\psi_k|ae^{\pm iN\psi}\big\|_2\le C_\eta ,
 \quad D=|{-i\partial_k}|,\quad N\ge0 .
\]
For $N\le1$ this follows from the derivative norm identity. For a positive
phase derivative at $N\ge1$, compare $D$ with $-i\partial_k$.
The discrepancy has multiplier $2j$ on mode $-j<0$ only. In that
coefficient's Fourier integral twice integrating by parts gives
$C_\eta(N+j)^{-2}$ since the derivative is bounded below by
$c_\eta(N+j)$ and its next two derivatives are $O_\eta(N)$.
The squared discrepancy is at most $C_\eta\sum_{j\ge1}j^2/(N+j)^4
\le C_\eta/N$. The differential multiplier costs at most the derivative
of $a$ after the principal term is removed. Reverse its sign for the other
phase direction. This is a full-circle estimate on the zero-extended
test, not a replacement by uncoupled momentum noise.

Correct the aligned field $Pn$ by $Pc/\tau$ with
$c=n\times n_s/(4R)$. Its clean residual is $Pc_s/\tau$ and its
$B$-damping is $O_\eta(\lambda)$. The rotating-frame generator is
$(-4\tau R e_1-\theta_s e_3)\times$. Adding
$-\theta_s(Y_\mu)_3 e_1/(4\tau R)$ to the transverse frame vector
cancels the leading unwanted longitudinal term: $(Y_\mu)'_3
=-4\tau R(Y_\mu)_2-\mu|\partial_k\Phi|(Y_\mu)_3$.
The residual due to the correction, after the torque cancellation, is
bounded in time-integrated norm by $C_\eta/\tau$ by the integrated
attenuation estimate. The correction has bounded $H^1$ norm, since
its factor $\tau^{-1}$ cancels the differentiated phase scale, so its
$B$-damping costs $O_\eta(\lambda)$. Finally the multiplier bound applied
to the two circular polarizations shows
\[
 \big\|\lambda B(EY_\mu)-\mu|\partial_k\Phi(s,0,k)|EY_\mu\big\|_2
 \le C_\eta\lambda .
\]
This cancels the principal attenuation derivative in the clean residual.
The corrected initial field differs from $U$ by $O_\eta(\tau^{-1})$.
Full-circle dissipative contraction and Duhamel then give
\[
 \sup_s\|P_\lambda(s,0)U-(Pn+EY_\mu)\|_2
 \le C_\eta(\tau^{-1}+\lambda).
\]
The constants may depend on the fixed compact support and input, but not
on $\mu$; no moving support or loss estimate for a derivative of the
noisy error is used.

\paragraph{Cutoff removal and the signed limit.}
Use this approximation on cutoff versions of the actual smooth
inputs $u$ in the late term and $z_{\rm in}=(u-n(0))/(e^{ik}-1)$
in the early weighted term. If initial neighborhoods of total
width $O(\eta)$ are removed, the corresponding propagated
tail is $O(\sqrt\eta)$ in $L^2$ by contraction. For the late
test its integrated pairing costs at most
$C\sqrt\eta\int_{s_*}^1\|Bb\|_2ds$; for the early weighted
test it costs $C\sqrt\eta\sup_{s}\||k|Bb\|_2$ because the
factor $W$ stays outside the noisy evolution. No pointwise
bound on noisy momentum data near the crossing is needed.
Multiply the leading early field by $W$ only after its
transport: its aligned component is $(p-1)n$ with the cutoff,
not zero. The aligned late component is $pn$.

For a fixed cutoff and noncritical time the differentiated clean
endpoint expansion from the susceptibility proof applies on
the support. Its transverse correction is perpendicular to
the aligned fields. The incoming damped transverse component
paired with $Bn$ oscillates with the incoming phase; paired
with the backward transient it oscillates with the full
phase $\Phi(1,0)$. The scalar attenuation has uniformly bounded momentum derivatives for all $\mu\ge0$ on the fixed regular support.
Thus nonstationary integration makes both pairings vanish
uniformly in $\mu$. The genuine time envelopes from the
late $Bb$ and early $W^*Bb$ bounds permit taking the limit in
the time integral. Then remove the cutoff. Combining $(p-1)n$
with the clean-limit midpoint term restores $pn$ on the early
half, giving exactly $C_*$ and proving the claimed limit.

This strengthens the bounded-$\lambda\tau$ result
while keeping $\lambda\to0$. The proof does not determine an
optimal sweep, independent-momentum noise statistics, or a finite
positive-$\lambda$ slow-sweep law. The midpoint test bound does not settle the boundary scale $\lambda\sqrt\tau\asymp1$; it does not establish a physical obstruction. The thermodynamic limit remains
first and the same actual product preparation is used throughout.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance
from generative AI in mathematical research and manuscript preparation. The AI
assistant contributed to the mathematical arguments and drafted most of the
manuscript.

\section*{Data and reproducibility}
No external data or numerical fitting are used. The supplementary script
checks Pauli signs, physical string weights and the unit shift identity.
\end{document}